\documentclass[12pt,reqno]{amsart}
\usepackage[a4paper,margin=1in,headheight=15pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage{mathtools}
\usepackage[bookmarksnumbered,linktoc=page,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Small scale mass equidistribution on the modular surface},
  pdfauthor={Haozhe Gou and Xin Wang},
  pdfkeywords={Hecke-Maass forms, Planck scale, fourth moments, simultaneous nonvanishing}
}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\HH}{\mathbb H}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Op}{\operatorname{Op}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\pair}{\mathcal P_2}
\allowdisplaybreaks[2]
\title[Small scale mass equidistribution on the modular surface]{Small scale mass equidistribution on the modular surface}
\author{Haozhe Gou}
\address{School of Mathematics, Shandong University, Jinan 250100, China}
\email{haozhegou@gmail.com}

\author{Xin Wang}
\address{Yau Mathematical Sciences Center, Tsinghua University, Beijing 100048, China}
\email{wang\_xin@tsinghua.edu.cn}

\date{}
\begin{document}
\begin{abstract}
We prove the level-one case of the Humphries--Khan conjecture on small-scale mass equidistribution. For Hecke--Maass cusp forms $f$ of spectral parameter $T$, equidistribution in probability on randomly centred balls of radius $R$ holds if and only if $TR\to\infty$.
For random translates of a probability measure  $\sigma_T$ on the hyperbolic plane, the criterion is $\sup_z\sigma_T(B(z,1/T))\to0$.

\end{abstract}
\maketitle

\section{Introduction}
Let $\Gamma=\SL_2(\Z)$ and let $\mathbb X=\Gamma\backslash\mathbb H$
be the modular surface with hyperbolic measure $\dd \nu=\dd x\,\dd y/y^2$.
Let $f$ be a Hecke--Maass cusp form on
$\mathbb X$ with Laplace eigenvalues $1/4+t_f^2$ and normolized  
\[
\int_X f^2\dd\nu=1.
\]

The quantum unique ergodicity conjecture of Rudnick and Sarnak \cite{RS}
predicts the equidistribution of  eigenfunctions on compact
negatively curved manifolds.
For Hecke--Maass cusp forms on $\mathbb X$,  Lindenstrauss \cite{Lin} and
Soundararajan \cite{Sou} shows that
$\int_X\psi f^2\dd\nu\to\int_X\psi\dd\nu$ for fixed
$\psi\in C_c^\infty(X)$ as $t_f\to\infty$. 

We ask how far one may
shrink the support of the test measure when its position and
orientation are chosen at random. For a ball the answer depends
on its radius, and for a thin rectangle on its longer side. We
give a criterion for arbitrary probability measures, taking limits
along any sequence of forms.

\subsection{The mass criterion}
Let $G=\PSL_2(\R)$ and let $\mu$ be Haar probability on the oriented
frame bundle $Y=\Gamma\backslash G$. For $g\in Y$ and a probability
measure $\sigma=\sigma_T$ on $\HH$, we define
\begin{equation} 
\label{eq:Asigma}
 A_\sigma(g)=\int f(gz)^2\dd\sigma(z),\qquad
 m_T(\sigma)=\sup_z\sigma(B(z,1/T)),
 \end{equation}
 and 
\begin{equation}\label{eq:IT}
   I_T(\sigma)=2\iint J_0(Td(z,w))^2\dd\sigma(z)\dd\sigma(w).  
 \end{equation}
Here $d$ and $B$ denote hyperbolic distance and open discs, and
$J_\alpha$ is the Bessel function of the first kind. We choose $\sigma$
before $g$, allowing dependence on $f$ and unbounded support.
Write $\PP_W=W\mu$ and $\E_W$ for the corresponding expectation.

\begin{theorem}\label{thm:criterion}
Let $W\in L^1(Y)$ be a fixed probability density. As $T$ tends to
infinity, $A_\sigma$ converges to one in probability with respect
to $\PP_W$ if and only if
\[
 m_T(\sigma)=o(1).
\]
If $W$ is bounded, the same condition is necessary and sufficient
for $A_\sigma$ to converge to one in $L^2(W\dd\mu)$. In this case
we have, uniformly in $\sigma$,
\begin{equation}\label{eq:variance}
 \E_W A_\sigma=1+o_W(1),\qquad
 \var_{W\mu} A_\sigma=I_T(\sigma)+o_W(1).
\end{equation}
\end{theorem}
In particular, one may restrict the frame to any fixed measurable
set of positive measure. For $W=1$ the mean is exactly one, by
invariance. The uniformity in \eqref{eq:variance} will be useful
even for measures supported on finitely many points. For example,
if $\sigma$ assigns equal mass to $N$ points at mutual distances
at least $2/T$, the condition is simply that $N\to\infty$.

For normalized arclength on a geodesic segment of length $R$ and
normalized area on a disc of radius $R\le1$ we have, respectively,
\[
 m_T(\sigma)=\min(1,2/(TR)),\qquad
 m_T(\sigma)\asymp\min(1,(TR)^{-2}).
\]
In either case the criterion is $TR\to\infty$. For signed measures
the criterion takes a different form. It involves the Fourier
transforms of all vague limits obtained by rescaling at the wavelength
$1/T$, as we explain in \eqref{eq:signed}.

How large can the variance be if every disc of radius $1/T$ has
mass at most $m$? Put
\begin{equation}\label{eq:constants}
 C_0=\frac{32}{3\pi^2},\qquad
 \kappa=\frac4\pi\int_0^2\frac{J_0(s)^2}{\sqrt{4-s^2}}\dd s .
\end{equation}
For fixed bounded $W$, Theorem~\ref{thm:extrema} gives $C_0\sqrt m+O(m^{2/3})$
for the limiting supremum as $m\downarrow0$. Under the reverse constraint
$m_T(\sigma)\ge m$ the limiting infimum is exactly $\kappa m^2$.
A uniform disc attains the first bound to leading order. For the
second, one places mass $m$ on a circle of radius just below $1/T$
and disperses the rest.

\subsection{Small balls}
For balls of radius $R$ about a random centre, Humphries and Khan
\cite[Conjecture~1.5 and Theorem~1.7]{HK} conjectured equidistribution at fixed level
for $R\gg T^{-\delta}$, $0<\delta<1$, and proved a quantitative result
for dihedral forms. At level one Humphries \cite[Theorem~1.17]{Hum}
treated $R\asymp T^{-\delta}$ under the generalized Lindel\"of hypothesis.

Let $A_R H$ be the average of $H$ on the metric ball of radius $R$
in $X$, and $B_R H$ the average of its lift on the disc about a lift
of the centre. The latter counts points with multiplicities. The two
averages can differ in the cusp and near elliptic points.

\begin{theorem}\label{thm:balls}
Let $M_R=A_R$ or $B_R$, with $0<R\le1$. Then $M_R(f^2)\to1$ in
$\nu$-probability if and only if $TR\to\infty$. Moreover, if
$0<R_0\le1$ and $TR_0\to\infty$, then
\begin{equation}\label{eq:balls-max}
 \int_X \sup_{R_0\le R\le1}|M_R(f^2)-1|^2\dd\nu=o(1).
\end{equation}
If $TR\to c<\infty$, both the variance and the mean square about
one tend to
\begin{equation}\label{eq:balls-var}
 \mathcal V(c)=\frac2{\pi^2}\int_D\int_D
          J_0(c|v-w|)^2\dd v\dd w ,
\end{equation}
where $D$ is the Euclidean unit disc. We have $\mathcal V(0)=2$,
$\mathcal V(c)>0$ for finite $c$, and
$\mathcal V(c)=C_0/c+O(c^{-2}\log c)$ for $c\ge2$.
\end{theorem}

This proves the level-one case of \cite[Conjecture~1.5]{HK}
and allows $TR_0$ to grow arbitrarily slowly. For instance, we may
take $R_0=(\log\log T)/T$ in \eqref{eq:balls-max}. The
asymptotic for $\mathcal V(c)$ concerns the limiting function, with
$T\to\infty$ taken first. For rectangles of length $L\ge L_0$ and
width at most $L$, we allow the density to vary with the frame.
The precise condition for the maximal estimate is
$(1+B_T)/(TL_0)\to0$, where $B_T$ bounds the average longitudinal
variation. See Theorem~\ref{thm:rectangles}. In particular, for
normalized area the width may tend to zero arbitrarily rapidly,
provided that $TL_0\to\infty$.

\subsection{Hecke translates}
Put $F=f^2-1$. A second application of the four-point function
concerns the spectral expansion of $F$. We allow a Hecke operator
in the expansion, normalized by
\begin{equation}\label{eq:Hnormal}
 T_m H(z)=\frac{1}{\sqrt m}\sum_{ad=m}\sum_{0\le b<d}
 H\left(\frac{az+b}{d}\right),
 \qquad T_m f=\lambda_f(m)f.
\end{equation}
Let $\{u_j\}$ be a real orthonormal Hecke basis of the cuspidal
subspace of $L^2(X,\nu)$, with each $u_j$ of definite parity. Write
$\Delta u_j=\lambda_j u_j$ and $T_m u_j=\lambda_j(m)u_j$.
We use $\nu$ for inner products on $X$ and take the first argument
to be linear.
For $r,m\ge1$, put
\begin{align}
 D_r&=r\prod_{p\mid r}(1+p^{-1}),\qquad
 c_r(f)=\frac{\sqrt r}{D_r}
       \sum_{e^2\mid r}\frac{\mu_{\rm ar}(e)}{e}\lambda_f(r/e^2),
       \label{eq:Hcr}\\
 C_m(f)&=\frac1{\sqrt m}\sum_{e^2\mid m}
                 D_{m/e^2}c_{m/e^2}(f)^2, \label{eq:HCm}
\end{align}
where $\mu_{\rm ar}$ is the M\"obius function. In particular,
$C_1(f)=1$ and $C_p(f)=\sqrt p\,\lambda_f(p)^2/(p+1)$ for a prime $p$.

\begin{theorem}\label{thm:hecke}
For any fixed positive integer $m$ and any bounded continuous
function $h$ on $[0,\infty)$, we have
\begin{equation}\label{eq:Hspectrum}
 \sum_{j\ {\rm even}}\lambda_j(m)h\left(\frac{\sqrt{\lambda_j}}T\right)
 |\langle f^2,u_j\rangle|^2
 =
 \frac{4C_m(f)}{\pi}\int_0^2\frac{h(s)}{\sqrt{4-s^2}}\dd s
 +o_{m,h}(1).
\end{equation}
\end{theorem}

For $m=1$ the limiting measure has mass two. For general $m$
the factor $C_m(f)$ may vary with $f$. Using \eqref{eq:Hspectrum}
for all fixed $m$ allows us to prescribe finitely many local
conditions on the forms in the spectral expansion. Write $\Ad f$
for the adjoint lift of $f$, which at level one is its symmetric
square lift \cite{GJ}.

\begin{corollary}\label{cor:nv}
Fix nonempty open intervals $J\subset(0,2)$ and $I_p\subset(-2,2)$
for primes $p$ in a fixed finite set $S$. Let $\mathcal J$ consist of
the even $u_j$ with $\sqrt{\lambda_j}/T\in J$ and $\lambda_j(p)\in I_p$
for each $p\in S$. Then
\begin{equation}\label{eq:periodmass}
 \liminf_{T\to\infty}\sum_{u_j\in\mathcal J}
               |\langle f^2,u_j\rangle|^2>0 .
\end{equation}
Moreover, for every $\eps>0$,
\begin{equation}\label{eq:nonvanishing}
 \#\big\{u_j\in\mathcal J:
 L(1/2,u_j)L(1/2,u_j\times\Ad f)\ne0\big\}
 \gg_{\eps,J,S,(I_p)} T^{2/5-\eps}.
\end{equation}
\end{corollary}

Khan \cite{Khan} studied simultaneous nonvanishing for a fixed
$\mathrm{GL}_3$ form and holomorphic newforms of growing prime level.
Here $\Ad f$ varies with $T$, and we can restrict both the spectral
parameter and finitely many Hecke eigenvalues of $u_j$. The main
point is \eqref{eq:periodmass}. The bound \eqref{eq:nonvanishing}
then follows from the second moment of $L(1/2,u_j\times\Ad f)$
and the twelfth moment of $L(1/2,u_j)$.

The coefficients $C_m(f)$ also describe the effect of a Hecke
average on the mass criterion. With $T_m$ acting on frames, we have
\begin{equation}\label{eq:joint}
 \E_W |T_m(A_\sigma-1)|^2
 =\left(\sum_{e\mid m}C_{m^2/e^2}(f)\right)I_T(\sigma)+o_{m,W}(1)
\end{equation}
for fixed $m$ and bounded $W$, uniformly in $\sigma$. The term $e=m$
is one and all terms are nonnegative. Consequently, for every fixed
probability density $W\in L^1(Y)$, the normalized Hecke average
$T_m A_\sigma/(T_m1)$ converges to one in $\PP_W$-probability
if and only if
\[
 m_T(\sigma)=o(1).
\]

\subsection{Outline of the proof}
The local calculation is suggested by Berry's random wave model
\cite{Berry}. In a smooth orthonormal frame put
$f_v(z)=f(\exp_z(v/T))$ and $K(v)=J_0(|v|)$. For $\psi$ smooth and compactly
supported in the frame patch we show that
\begin{align}
 \int_X\psi f_{v_1} f_{v_2} f_{v_3} f_{v_4}\dd\nu
 ={}&\int_X\psi\dd\nu\,\big\{
 K(v_1-v_2)K(v_3-v_4)\notag\\
 &+K(v_1-v_3)K(v_2-v_4)
 +K(v_1-v_4)K(v_2-v_3)\big\}+o(1).\label{eq:local}
\end{align}
At $v_1=\cdots=v_4=0$ this is the local case of Zhu's theorem
\cite[Theorem~1.1]{Zhu}. For the unweighted fourth moment,
Buttcane and Khan \cite[Theorem~1.1]{BK} had obtained a power
saving under the generalized Lindel\"of hypothesis.

To see how the different displacements enter, take Fourier
transforms in the $v_j$. The four frequencies are unit vectors
whose sum is zero. In the plane they occur in opposite pairs.
For two nonparallel pairs the div--curl lemma determines the
contribution in terms of the second moments. The difficulty lies
in the collinear directions, where the three pairings meet.
In Section~\ref{sec:local} we show that any additional contribution
there is nonnegative at the origin. The upper bound
$\int_X f^4\dd\nu\le3+o(1)$ from Zhu then suffices to remove it.
The same argument gives a joint formula for the lifts of $f$ to
a common finite cover.

On taking $v_1=v_2=v$ and $v_3=v_4=w$ in \eqref{eq:local}, we
obtain $2K(v-w)^2$ for the covariance of the squares. To deduce
Theorem~\ref{thm:criterion} we need this estimate uniformly for
points at arbitrary distances. We must also rule out large values
on sets of small measure, since a positive limiting variance alone
does not preclude convergence in probability. We do this in
Section~\ref{sec:criteria}. In Sections~\ref{sec:extrema} and~\ref{sec:sets}
we estimate the Bessel integral and prove the maximal estimates.
Finally, in Section~\ref{sec:hecke} we recover \eqref{eq:Hspectrum} by
taking circular means on a Hecke correspondence.

We write $dA=dx\,dy/y^2$, use probability measure $d\omega$ on
$S^1$ and take $\widehat a(\xi)=\int e^{-ix\cdot\xi}a(x)\dd x$.
In particular $K(v)=\int e^{iv\cdot u}\dd\omega(u)$.

\section{The four-point function}\label{sec:local}

Fix finitely many transformations $\gamma_i$ represented by rational
matrices of positive determinant, including $\gamma_0=1$. Choose a
torsion-free subgroup $\Gamma'$ of finite index in $\Gamma$ contained
in every $\gamma_i^{-1}\Gamma\gamma_i$. After clearing denominators
one can take a principal congruence subgroup of level at least three
divisible by all the determinants.
On $X'=\Gamma'\backslash\HH$ with probability area $\nu'$ put
\[
 g_i=f\circ\gamma_i,\qquad d_{ij}=\langle g_i,g_j\rangle_{X'}.
\]
Each map to $X$ preserves probability area under pushforward. In
particular $\|g_i\|_2=1$. We denote by $\pair(k)$ the pairings of
$\{1,\ldots,k\}$, with the set empty for $k$ odd.

\begin{theorem}\label{thm:local}
Let $1\le k\le4$, choose indices $r_1,\ldots,r_k$ and let $\psi$
be smooth and compactly supported in a frame patch on $X'$. Then
\begin{align}
 &\int_{X'}\psi(z)\prod_{j=1}^k
      g_{r_j}(\exp_z(v_j/T))\dd\nu'(z)\notag\\
 &\qquad=\int_{X'}\psi\dd\nu'\!
    \sum_{\mathcal P\in\pair(k)}
       \prod_{\{i,j\}\in\mathcal P}d_{r_i r_j}K(v_i-v_j)+o(1).
 \label{eq:cover}
\end{align}
The error tends to zero in $C^\infty_{\loc}((\R^2)^k)$ as a function
of the displacements, expressed in the chosen smooth orthonormal frame.
\end{theorem}

Taking all indices zero gives \eqref{eq:local} by lifting the test
function. We prove the theorem on any subsequence on which
$d_{ij}\to d^*_{ij}$ for all $i,j$.

\subsection{Second moments on the cover}
The only input we require from Zhu \cite[Theorem~1.1]{Zhu} is
\begin{equation}\label{eq:upper}
 \limsup_{T\to\infty}\int_{X'}g_i^4\dd\nu'
 =\limsup_{T\to\infty}\int_X f^4\dd\nu\le3 .
\end{equation}
For the moment we use only $\|g_i\|_4\ll1$.

Let $h=T^{-1}$ and let $dL$ denote Liouville probability measure on
$S^*X'$. For a compactly supported smooth symbol $a$ on $T^*X'$,
let $\Op_h(a)$ be a properly supported semiclassical quantization.
We have
\begin{equation}\label{eq:micro}
 \langle\Op_h(a)g_i,g_j\rangle\longrightarrow
             d^*_{ij}\int a\dd L .
\end{equation}
For $i=j$ this follows from microlocal quantum unique ergodicity
\cite{Lin,Sou} on $X$. Indeed, off the preimages of the elliptic
points, the map induced by $\gamma_i$ is locally an isometry. On
one such sheet both normalized integrals acquire the reciprocal of
the degree of this map, and the symbol is transported by the
cotangent map. To remove small neighbourhoods of the preimages of
the elliptic points, insert a spatial cutoff on the output of
$\Op_h(a)$. The error on the omitted set $E$ is
$O_a(\nu'(E)^{1/4})$, by the uniform $L^2$ operator bound and
$\|\mathbf1_E g_i\|_2\le\nu'(E)^{1/4}\|g_i\|_4$.

For general $i,j$, Cauchy's inequality bounds any limit functional
in \eqref{eq:micro} by $\|a\|_{L^2(dL)}$, on applying the diagonal case to
$\Op_h(a)^*\Op_h(a)$. It is invariant under geodesic flow since
$\langle[h^2\Delta,\Op_h(a)]g_i,g_j\rangle=0$.
After division by $h/\mathrm i$, the principal symbol of the
commutator is the derivative of $a$ along the Hamiltonian flow of
$|\xi|_z^2$ \cite[Chapters~4 and~6]{Zwo}. On $S^*X'$ this is the
geodesic flow at twice unit speed. Ergodicity \cite{Hopf} makes
the density constant. Taking spatial
cutoffs tending to one and a frequency cutoff equal to one near
the unit cosphere gives the constant $d_{ij}^*$. The frequency
cutoff may be removed by ellipticity, and the cusp tails are
uniformly small by the same $L^4$ bound as above.

In the upper half-plane frame $(y\partial_x,y\partial_y)$ write
\[
 V^{(i)}(z,v)=g_i(z+hyv),\qquad z=x+iy,\quad v\in\R^2,
\]
identifying $\R^2$ with $\C$. Here $\Delta_v$ and $\Delta_z$ denote the
Euclidean Laplacians with the usual negative spectrum. For $h$ small
in terms of $B$ we have, locally in $z$,
\begin{equation}\label{eq:ell}
 \left\|\sup_{|v|\le B}|\partial_v^\alpha V^{(i)}(\cdot,v)|\right\|_4
       \ll_{B,\alpha}1 .
\end{equation}
In fact $-\Delta_v V^{(i)}=(1+h^2/4)(1+hv_2)^{-2}V^{(i)}$.
Apply the interior elliptic estimate on $|v|\le B+1$ and integrate
in $z$, using \eqref{eq:upper} and a change of variables. Thus we may
replace $z+hyv$ by $\exp_z(hv)$ at cost $O(h)$ locally in $L^4$,
also after differentiation in $v$. By \eqref{eq:micro},
\begin{equation}\label{eq:pair}
 V^{(i)}(\cdot,v)V^{(j)}(\cdot,w)\rightharpoonup d_{ij}^* K(v-w)
                       \quad\text{in }L^2_{\loc}.
\end{equation}
Indeed, after microlocalizing to $y|\xi|=1$, displacement multiplies
the symbol by $e^{iyv\cdot\xi}$, as follows by evaluating the kernel
with phase $(z-z')\cdot\xi/h$ at $z+hyv$. The omitted part is
negligible in local Sobolev norms by ellipticity. The same calculation
gives \eqref{eq:pair} with derivatives in $v,w$.

\subsection{Two identities for the four-point function}
Fix four indices and abbreviate $V^{(r_j)}(z,v_j)$ to $V_j$.
By \eqref{eq:ell} we may pass to a further subsequence on which
\[
 Q_\psi(v_1,\ldots,v_4)=\lim_{T\to\infty}\int\psi\prod_{j=1}^4V_j\dd\nu'
\]
exists locally smoothly for all tests and indices, by a diagonal
argument. H\"older's inequality and a change of variables for each
fixed displacement give $|Q_\psi|\ll\|\psi\|_\infty$ uniformly in the displacements.
Write it as the inverse Fourier integral of a distribution
$\mathcal T$ in the convention $e^{i\sum v_j\cdot u_j}$.
The equations in $v_j$ give $(|u_j|^2-1)\mathcal T=0$.
Thus $\mathcal T$ acts on restrictions to $(S^1)^4$.
Let $\mathcal W$ be the measure corresponding in the same way to
the main term of \eqref{eq:cover}, with $d_{ij}^*$ in place of
$d_{ij}$, and put $\mathcal D=\mathcal T-\mathcal W$.

We claim that
\begin{align}
 (u_1+u_2+u_3+u_4)\mathcal D&=0,\label{eq:sum}\\
 \det(u_i-u_j,u_k-u_l)\mathcal D&=0
       \quad(\{i,j,k,l\}=\{1,2,3,4\}).\label{eq:det}
\end{align}
With Euclidean derivatives in $z$ the chain rule and \eqref{eq:ell} give
\[
 h\nabla_z V_j=y^{-1}\nabla_{v_j}V_j+O(h),\qquad
 (-h^2\Delta_z-y^{-2})V_j=O(h)
\]
in local $L^4$. Integrating $h\nabla_z(\prod_j V_j)$ against $y\psi$
proves \eqref{eq:sum}, since $\mathcal W$ is supported on opposite pairs.

For \eqref{eq:det} put
\[
 J_{ij}=\frac{h}{2\mathrm i}(V_j\nabla_z V_i-V_i\nabla_z V_j).
\]
Both $J_{ij}$ and its divergence are bounded in local $L^2$, since
the terms involving $y^{-2}$ cancel. Hence $\det(J_{ij},J_{kl})$
converges distributionally to the determinant of the weak limits.
This is the div--curl lemma of Murat and Tartar \cite{Murat}, applied
after rotating one field by a right angle. For completeness, multiply
the fields by smooth cutoffs incorporating
the test in one of them and extend to a coordinate torus. In the
integral of the determinant the modes $n,-n$ with $|n|\le N$ pass
to the limit. For $|n|>N$ the two components perpendicular to $n$
are parallel. The components along $n$ have $\ell^2$ norm
$O(1/N)$ by the divergence bounds, giving the assertion.

By \eqref{eq:pair} the weak limit of $J_{ij}$ is
\[
 \frac{d_{r_i r_j}^*}{y}\int u e^{i(v_i-v_j)\cdot u}\dd\omega(u).
\]
Expanding $4y^2\det(J_{ij},J_{kl})$ under the integral gives the
multiplier in \eqref{eq:det} applied to $\mathcal T$. The weak
limits give its value on the pairing $ij|kl$ of $\mathcal W$.
On the other two pairings the determinant vanishes. This proves
\eqref{eq:det}.

\subsection{Collinear directions}
Four unit vectors with zero sum occur in opposite pairs, since
a nonzero sum of two unit vectors determines the two up to order.
The determinant for such a pairing is nonzero unless all four
directions are collinear. Hence $\mathcal D$ is supported on the
three circles $u_j=\epsilon_j u$, where $\epsilon_1=1$ and
$\sum\epsilon_j=0$. We must also rule out normal derivatives of
distributions on these circles.

Consider the circle through $(u,u,-u,-u)$. Write $u_j=\epsilon_j
(\cos t_j\,u+\sin t_j\,u^\perp)$, where $u^\perp$ is the positive
quarter turn of $u$. To first order at $t=0$ the relevant multipliers
in \eqref{eq:sum} and \eqref{eq:det} are
\begin{align*}
 u^\perp\cdot(u_1+u_2+u_3+u_4)&=t_1+t_2-t_3-t_4+O(|t|^2),\\
 \tfrac12\det(u_1-u_3,u_2-u_4)&=-t_1+t_2-t_3+t_4+O(|t|^2),\\
 \tfrac12\det(u_1-u_4,u_2-u_3)&=-t_1+t_2+t_3-t_4+O(|t|^2).
\end{align*}
These three rows are independent and annihilate $(1,1,1,1)$, the
tangent direction to the circle. Hence the three multipliers may
be used as local coordinates $s_1,s_2,s_3$ normal to the circle.
If $\theta$ is the remaining coordinate and $a(\theta,0)=0$, then
\[
 a(\theta,s)=\sum_{\ell=1}^3s_\ell
    \int_0^1(\partial_{s_\ell}a)(\theta,ts)\dd t .
\]
Thus $\mathcal D(a)=0$ by \eqref{eq:sum} and \eqref{eq:det}. Permuting the indices deals with the other two
circles. A partition of unity now shows that $\mathcal D$ depends
only on the restriction of a test function to the three circles.

Take $\psi\ge0$ and real smooth cutoffs $\chi_n$ on arcs of length
$\delta$ with bounded overlap and $\sum_n\chi_n^4=1$. For each sign
pattern put
\[
 B_\epsilon(u_1,\ldots,u_4)=
       \sum_n\prod_{j=1}^4\chi_n(\epsilon_j u_j).
\]
For small $\delta$ this equals one on the indicated circle and zero
on the other two. In particular, for any smooth $a$ on $(S^1)^4$,
\[
 \mathcal D(a)=\sum_{\epsilon}\mathcal D(aB_\epsilon).
\]
When all indices are equal, permutation symmetry makes the three
terms for $a=1$ equal. Since $d_{ii}^*=1$, we obtain
\[
 \mathcal D(B_\epsilon)=\tfrac13\mathcal D(1),\qquad
 \mathcal W(B_\epsilon)=2\int\psi\dd\nu'
              \sum_n\left(\int\chi_n^2\dd\omega\right)^2\ll_\psi\delta .
\]
Indeed, of the three pairings only the two which match each plus
sign with a minus sign contribute. Also
$\int\chi_n^2\dd\omega\ll\delta$ and $\sum_n\int\chi_n^2\dd\omega\ll1$.

For arbitrary indices we insert the factor
$a_v(u)=e^{i\sum_j v_j\cdot u_j}$. Choose Schwartz functions
$\kappa_n$ such that
$\int\kappa_n(t)e^{it\cdot u}\dd t=\chi_n(u)$ on the circle, by
extending $\chi_n$ smoothly to an annulus. Put
\[
 L_{j,n}(z)=\int_{|t|\le R}\kappa_n(t)V^{(r_j)}(z,v_j+t)\dd t .
\]
Write $L_{j,n}^{[1]}=L_{j,n}$ and
$L_{j,n}^{[-1]}=\overline{L_{j,n}}$.
As the waves are real, the conjugate kernel gives the multiplier
$\overline{\chi_n(-u)}=\chi_n(-u)$. Thus
\[
 \mathcal T(a_vB_\epsilon)
 =\lim_{R\to\infty}\lim_{T\to\infty}
       \int\psi(z)\sum_n\prod_{j=1}^4 L_{j,n}^{[\epsilon_j]}(z)\dd\nu'(z).
\]
Here $\delta$ is fixed. For fixed $R$ the convergence defining
$Q_\psi$ is uniform on the domain of integration. We may then remove
the truncations by the boundedness of $Q_\psi$ and the rapid decay
of the $\kappa_n$.

First take all indices equal to $i$, all $v_j=0$ and
$\epsilon=(+,+,-,-)$. We obtain
\[
 0\le\lim_{R\to\infty}\lim_{T\to\infty}
    \int\psi\sum_n |L_{1,n}|^4\dd\nu'
   =\mathcal T(B_\epsilon)
   =\tfrac13\mathcal D(1)+O_\psi(\delta).
\]
Letting $\delta\to0$ gives $\mathcal D(1)\ge0$. Since the argument
applies on a further subsequence of any subsequence, we have
\[
 \liminf_{T\to\infty}\int_{X'}\psi g_i^4\dd\nu'
 \ge 3\int_{X'}\psi\dd\nu'\qquad(\psi\ge0).
\]
A partition of unity extends this inequality to all nonnegative
$\psi\in C_c^\infty(X')$. Suppose by scaling that $0\le\psi\le1$
and choose $0\le\chi_R\le1$ smooth of compact support, equal to
one on $\supp\psi$, with $\int\chi_R\dd\nu'\to1$. Applying the lower
bound to $\chi_R-\psi$ and using \eqref{eq:upper}, we get
\[
 \limsup_{T\to\infty}\int_{X'}\psi g_i^4\dd\nu'
 \le 3-3\int_{X'}(\chi_R-\psi)\dd\nu'.
\]
Letting $R\to\infty$ gives
\begin{equation}\label{eq:Zhu}
 \int_{X'}\psi g_i^4\dd\nu'\longrightarrow3\int_{X'}\psi\dd\nu'
\end{equation}
for every smooth compactly supported $\psi$, and by exhaustion
also for $\psi=1$. In particular $\mathcal D(1)=0$ and
$\mathcal T(B_\epsilon)\ll_\psi\delta$ for a single index.

Returning to arbitrary indices and $\psi\ge0$, apply H\"older's
inequality in $z,n$ before passing to the limits. This gives
\[
 \left|\int\psi\sum_n\prod_{j=1}^4 L_{j,n}^{[\epsilon_j]}\dd\nu'\right|
 \le \prod_{j=1}^4\left(\sum_n\int\psi(z)|L_{j,n}(z)|^4\dd\nu'(z)\right)^{1/4}.
\]
The sum in the $j$th factor tends, in the same order of limits, to
$\mathcal T(B_{(+,+,-,-)})$ with all indices equal to $r_j$.
Indeed the four displacements are now all $v_j$, giving the
factor $e^{iv_j\cdot\sum_i u_i}$, which may be removed by
\eqref{eq:sum} and the support of $\mathcal W$. Each sum is
therefore $O_\psi(\delta)$ in the limit. It follows that
$|\mathcal T(a_vB_\epsilon)|\ll_\psi\delta$. Direct integration
gives the same bound for $\mathcal W$ since $|d_{ij}^*|\le1$.
Summing over the three patterns and letting $\delta\to0$ gives
$\mathcal D(a_v)=0$ for all $v$, hence $\mathcal D=0$ by Fourier
uniqueness. General smooth tests follow by linearity.

For three waves use the same compactness argument. The analogue
of \eqref{eq:sum} leaves directions separated by $2\pi/3$.
Take a smooth partition of unity into $O(\delta^{-1})$ arcs
of length $\delta$ with bounded overlap and regularly spaced centres.
Only $O(\delta^{-1})$ triples of arcs meet this support. For a cutoff
$\chi$ in one arc the fourth power integral of the filtered wave,
in the two successive limits just used, is
$2(\int\psi\dd\nu')(\int\chi^2\dd\omega)^2=O_\psi(\delta^2)$
by the four-point formula. For $\psi\ge0$, H\"older with exponents
$4,4,4,4$ applied to three such waves and the constant one bounds
each triple by $O_\psi(\delta^{3/2})$. The sum is $O_\psi(\delta^{1/2})$.
The first moment vanishes because a single unit vector cannot sum
to zero. This proves \eqref{eq:cover} in the chosen frame.
A smooth change of frame replaces $v_j$ by an orthogonal transform
depending on $z$. Approximate the transformed displacements by
constants on a fine partition of unity and use \eqref{eq:ell}
for the error, also for derivatives. The pairings are unchanged.
This proves Theorem~\ref{thm:local}.

\begin{remark}\label{rem:upper}
The local lower bound above uses only microlocal equidistribution
and a bounded fourth moment. In particular, even without assuming
boundedness we have $\liminf_{T\to\infty}\int_X f^4\dd\nu\ge3$.
Indeed, if the lower limit is finite, apply the argument on a
subsequence attaining it and exhaust $X'$ by compact sets.
\end{remark}

\section{Mass against a measure}\label{sec:criteria}

\subsection{Uniform integrability}
We first show that
\begin{equation}\label{eq:ui}
 \lim_{A\to\infty}\limsup_{T\to\infty}\int_{|f|>A} f^4\dd\nu=0 .
\end{equation}
Since \eqref{eq:Zhu} tests against fixed functions, we must rule out
loss of fourth moments in the local weak limit. For this viewpoint
on Berry's conjecture see Ingremeau \cite{Ing} and Ab\'ert, Bergeron
and Le Masson \cite{ABL}. Let $H_T(v)=f(g\exp_{\mathrm i}(v/T))$
for $g$ distributed according to $\mu$. Each $H_T(v)$ has the law
of $f$ under $\nu$. The interior
estimate used in \eqref{eq:ell}, now on the universal cover, gives
\[
 \E_1\sup_{|v|\le B}|\partial^\alpha H_T(v)|^4
 \ll_{\alpha,B}\int_{|w|\le B+1}\E_1 |H_T(w)|^4\dd w\ll_{\alpha,B}1 .
\]
The moments up to order four converge to the pairings in
Theorem~\ref{thm:local} with $d_{ij}=1$. Indeed integrate over the
angle on regular compact patches. To justify the exhaustion,
fix a bound for the displacements and delete small neighbourhoods
of the elliptic points and a neighbourhood of the cusp. Write $E$
for the set of frames so deleted. For $T$ sufficiently large the
displaced points of these frames lie in slightly larger neighbourhoods.
Choose $0\le\chi\le1$ smooth and compactly supported in the regular
part, vanishing on these larger neighbourhoods. By the marginal law
and \eqref{eq:Zhu},
\[
 \E_1\big[\mathbf1_E|H_T(v)|^4\big]
 \le\int_X(1-\chi)f^4\dd\nu
 =3\int_X(1-\chi)\dd\nu+o_\chi(1).
\]
The last integral can be made arbitrarily small by the choice of
the neighbourhoods and $\chi$. H\"older's inequality deals with
the products of up to four factors.

On any subsequence we may pass to a further subsequence converging
in law in $C^\infty_{\loc}(\R^2)$ to a field $H$, by the derivative
bounds and Arzel\`a--Ascoli. The scaled metrics converge smoothly on
compact sets to the Euclidean metric, so $-\Delta_v H=H$ almost surely.
The law is stationary, since moving the reference frame a distance
$|a|/T$ in direction $a$ by parallel transport preserves Haar measure
and changes scaled coordinates by $v\mapsto v+a+o(1)$ locally smoothly.
For any finite real measure $\tau$ on $\R^2$ put
\[
 Z_\tau=\int H(v)\dd\tau(v),\qquad
 s_\tau=\int|\widehat\tau(u)|^2\dd\omega(u).
\]
We have $\E Z_\tau^2=s_\tau$ and $\E Z_\tau^4\le3s_\tau^2$.
Indeed, first take $\tau$ compactly supported. Integrating the
two- and four-point formulas against the corresponding products of
$\tau$ gives
\[
 \E_1\left(\int H_T\dd\tau\right)^2\longrightarrow s_\tau,\qquad
 \E_1\left(\int H_T\dd\tau\right)^4\longrightarrow 3s_\tau^2 .
\]
Here the pairing integral is $s_\tau$ by the formula for $K$.
The uniform fourth moment bound gives uniform integrability of
the squares, so the second moment passes to the limit in law.
Truncating the fourth power at a fixed height and then increasing
the height gives only the upper bound for $\E Z_\tau^4$ at this stage.
The general case follows by Minkowski's inequality since
$\sup_v\E|H(v)|^4\le3$.

We claim that $\E H(0)^4=3$. Divide the circle modulo antipodes
into $N$ equal arcs. In each pair of opposite arcs choose an even
smooth cutoff $m_j$ between zero and one supported in the interior,
equal to one except within $O(N^{-2})$ of the ends. Extend by a smooth
radial cutoff equal to one near the circle, keeping the pairs of
sectors disjoint and away from zero. Put
$Y_j=Z_{\psi_j\,dv}$ with $\widehat\psi_j=m_j$. The preceding bounds give
\[
 \sum_j\E Y_j^2=1+O(N^{-1}),\qquad
 \sum_j\E Y_j^4\ll N^{-1},\qquad
 \|H(0)-\textstyle\sum_jY_j\|_4\ll N^{-1/2}.
\]
For the last estimate take $\tau=\delta_0-\sum_j\psi_j\,dv$.
Then $1-\sum_j m_j$ is bounded by one on the circle and vanishes
outside the end intervals, of total length $O(N^{-1})$. Thus
\[
 \E\big|H(0)-\textstyle\sum_j Y_j\big|^4
 \le 3\left(\int_{S^1}\big|1-\textstyle\sum_jm_j(u)\big|^2
                   \dd\omega(u)\right)^2\ll N^{-2}.
\]

The Fourier transform of $\E\prod_{j=1}^4H(v_j)$ is supported on
$|u_j|=1$, $\sum u_j=0$, by the equation and stationarity. Hence
a product of four $Y_j$ has zero expectation if any index
occurs an odd number of times, since opposite directions belong
to the same pair of arcs. Thus
\[
 \E\Big(\sum_jY_j\Big)^4
 =3\E\Big(\sum_jY_j^2\Big)^2-2\sum_j\E Y_j^4\ge3-O(N^{-1}).
\]
Here we used $\E(\sum_jY_j^2)^2\ge(\sum_j\E Y_j^2)^2$. Letting
$N\to\infty$ and using the $L^4$ approximation to $H(0)$ proves
the claim.

Put $X_T=|H_T(0)|^4$ and $X_\infty=|H(0)|^4$. Along the subsequence
under consideration, $X_T$ converges in law to $X_\infty$ and
$\E_1 X_T\to3=\E X_\infty$. Since
$x\mathbf1_{x>2M}\le 2(x-\min(x,M))$ for $x\ge0$, we obtain
\begin{align*}
 \limsup_{T\to\infty}\E_1\big[X_T\mathbf1_{X_T>2M}\big]
 &\le 2\lim_{T\to\infty}\big\{\E_1X_T-\E_1\min(X_T,M)\big\}\\
 &=2\E (X_\infty-M)_+ .
\end{align*}
This tends to zero with $M\to\infty$. If \eqref{eq:ui} failed we
could choose $T_j,A_j\to\infty$ with the tail integrals bounded
away from zero. Extracting a subsequence as above and then taking
$M$ fixed and large contradicts this bound, since $A_j^4>2M$
eventually.

\subsection{Uniformity in the points}
We work on $Y'=\Gamma'\backslash G$ with Haar probability $\mu'$,
using the lifts of Section~\ref{sec:local}. Put
$F_{i,z}(g)=g_i(gz)^2-1$ and $\bar W=\int W\dd\mu'$.

\begin{proposition}\label{thm:cov}
For fixed $W\in L^\infty(Y')$, uniformly in $z,w\in\HH$,
\begin{align}
 \int W F_{i,z}\dd\mu'&=o_W(1),\label{eq:mean}\\
 \int W F_{i,z}F_{j,w}\dd\mu'
 &=2\bar W d_{ij}^2 J_0(Td(z,w))^2+o_W(1).\label{eq:cov}
\end{align}
\end{proposition}

\begin{proof}
The squares $|F_{i,z}|^2$, hence also all the products, are uniformly
integrable by \eqref{eq:ui} and the marginal law. Thus we may approximate
bounded weights in $L^2$ with a common $L^\infty$ bound, by truncating
the product first. This also gives uniformity for families of such
weights precompact in $L^2$. Integration along a geodesic gives
\begin{equation}\label{eq:lip}
 \|F_{i,z}-F_{i,w}\|_2\le d(z,w)\|\nabla F\|_2\ll Td(z,w),
 \qquad
 \|\nabla F\|_2^2=\tfrac43(T^2+1/4)\int_X f^4\dd\nu ,
\end{equation}
the identity following by integrating the eigenvalue equation against $f^3$.

Consider arbitrary sequences of points and put
$D=T\sinh d(z,w)$ and $H=\sinh d(\mathrm i,z)$. If $D,H$ are bounded,
write $z=a\mathrm i$, $w=a\exp_{\mathrm i}(v/T)$ with $a,v$ in compact
sets. Change $g$ to $ga$ and apply Theorem~\ref{thm:local} integrated
over the frame angle as above. This proves \eqref{eq:cov} by smooth
approximation, since the translates of $W$ vary in a compact set of
$L^2$. For $W=1$ this works whenever $D$ is bounded.

Write $k_\theta$ for rotation through angle $\theta$ about $z$. Then
\[
 \sinh(d(p,k_\theta p)/2)=\sinh d(p,z)|\sin(\theta/2)|.
\]
If $H/(1+D)\to\infty$ and $\bar W=0$, take
$R_l=k_{l/\sqrt{H(1+D)}}$, $1\le l\le N$. For fixed $N$ we have
$Td(w,R_lw)=o(1)$, whereas $R_l^{-1}R_k$ leaves every compact
set of $G$ for $l\ne k$. Thus \eqref{eq:lip} and right invariance
allow us to replace $W$ in \eqref{eq:cov} by $N^{-1}\sum_lW(\cdot R_l)$
at cost $o_N(1)$. By mixing \cite{HM} its $L^2$ norm tends to
$\|W\|_2/\sqrt N$. Truncate the product, let $T$ and then $N$ tend
to infinity, and remove the truncation. Subtracting $\bar W$ proves
\eqref{eq:cov} for bounded $D$ in all cases.

Suppose $D\to\infty$, $H=O(D)$. Now take $R_l=k_{l/D}$,
$w_l=R_l w$, $W_l=W(\cdot R_l)$. By invariance the integral is
\[
 \int F_{i,z}\bigg(\frac1N\sum_{l=1}^N W_lF_{j,w_l}\bigg)\dd\mu'.
\]
For fixed $N$ the rotations stay in a compact set and
$Td(w_l,w_k)\to|l-k|$. The weights $W_l\overline{W_k}$ are precompact
in $L^2$ by continuity of translation and the uniform $L^\infty$ bound.
Apply the bounded $D$ case to each pair. The upper limit of the squared
$L^2$ norm of the average is
\[
 \le\frac{2\|W\|_\infty^2}{N^2}\sum_{l,k\le N}J_0(|l-k|)^2
       \ll_W\frac{\log(2N)}{N}.
\]
Cauchy's inequality proves the assertion. For $W=1$ the argument
works for arbitrary $H$, so the mean-zero case above also settles
$H/D\to\infty$. This exhausts the cases on passing to subsequences.
For \eqref{eq:mean} use the two-point formula when $H$ is bounded
and the same mixing argument with $w=z$ otherwise.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:criterion}}
For a complex measure $\tau$ of total variation at most $B$ put
$D_\tau(g)=\int F(gz)\dd\tau(z)$, and extend $I_T$ to such measures
by conjugating the second factor in \eqref{eq:IT}. For a bounded
probability density $W$ on $Y$, lift the weight to $Y'$ and take
$i=j=0$. Integrating \eqref{eq:mean} and \eqref{eq:cov} gives
\[
 \E_W D_\tau=o_{B,W}(1),\qquad
 \E_W|D_\tau|^2=I_T(\tau)+o_{B,W}(1).
\]
For any measurable $E\subset Y$, Cauchy's inequality gives
\[
 \int_E |D_\tau|^2\dd\mu\le
 B^2\sup_{z\in\HH}\int_E|F(gz)|^2\dd\mu(g).
\]
By \eqref{eq:ui} the right side is uniformly small for small $\mu(E)$.
Thus the squares are uniformly integrable under $\mu$ and hence under
any bounded density. By Vitali's theorem, convergence of $D_\tau$ to
zero in $\PP_W$-probability is equivalent to $I_T(\tau)\to0$.
This equivalence holds also for $W\in L^1$.
Sufficiency follows by absolute continuity with respect to $\mu$.
For necessity choose $a>0$ so that $E=\{W\ge a\}$ has positive
measure. Since $\mu(E\cap A)\le a^{-1}\PP_W(A)$ for every measurable
$A$, the assertion follows by taking the bounded density
$\mathbf1_E/\mu(E)$.

For a probability measure $\sigma$, $D_\sigma=A_\sigma-1$.
With $m=m_T(\sigma)$ we have
\[
 m^2\ll I_T(\sigma)\ll mR+1/R\qquad(1\le R\le T).
\]
Indeed $J_0$ is positive on $[0,2]$, giving the lower bound by
restriction to one disc. A ball of radius $s/T$, $1\le s\le T$,
is covered by $O(s^2)$ discs of radius $1/T$ by area comparison.
Sum $J_0(x)^2\ll(1+x)^{-1}$ over dyadic annuli up to radius $R/T$
and use $O(1/R)$ beyond. Taking $R=\min(T,m^{-1/2})$ proves the theorem.

\subsection{Signed measures}
For the measures $\tau=\tau_T$ above, consider all vague subsequential
limits $\lambda$ of their images under $z\mapsto T\exp_{p_T}^{-1}z$
for arbitrary centres $p_T\in\HH$ and orthonormal frames there.
For every fixed probability density $W\in L^1(Y)$ we have
\begin{equation}\label{eq:signed}
 D_\tau\xrightarrow{\PP_W}0\quad\Longleftrightarrow\quad
 \widehat\lambda(\xi)=0\quad (|\xi|\le2)
 \quad\text{for every such }\lambda .
\end{equation}
Indeed, with $k(s)=2J_0(s)^2$, put $L_T(p)=\int k(Td(p,z))\dd\tau(z)$.
Then \eqref{eq:cov} and Cauchy's inequality give
\[
 \sup_p|L_T(p)|\le\|F\|_2\|D_\tau\|_2+o_B(1),\qquad
 |I_T(\tau)|\le B\sup_p|L_T(p)|.
\]
Along the subsequence giving $\lambda$,
$L_T(\exp_{p_T}(v/T))\to\int k(|v-u|)\dd\lambda(u)$ for fixed $v$,
by local convergence of scaled distances and the decay of $k$.
Thus the supremum tends to zero precisely when every such convolution
vanishes. For the reverse implication take nearly maximizing $p_T$
and extract a vague limit, possible by the total variation bound.
Since $k(|v|)$ is the Fourier transform of $2\omega*\omega$, whose
support is the closed disc of radius two, Fourier uniqueness and
continuity give \eqref{eq:signed}.

For example, push a nonzero real Schwartz density with Fourier
support in $3<|\xi|<4$ forward by $v\mapsto\exp_{\mathrm i}(v/T)$.
Its energy tends to zero by dominated convergence. The normalized
positive and negative parts give two averages whose difference
tends to zero although neither average tends to one.

\section{Extremal values of the variance}\label{sec:extrema}

Put $k(s)=2J_0(s)^2$. For a probability measure $\tau$ on $\R^2$ let
\[
 \mathcal I(\tau)=\iint k(|x-y|)\dd\tau(x)\dd\tau(y),\qquad
 M(m)=\sup_{\sup_x\tau(B(x,1))\le m}\mathcal I(\tau).
\]
We use open balls in both geometries.

\begin{theorem}\label{thm:extrema}
For a fixed bounded probability density $W$ and $0<m\le1$,
\begin{align*}
 \lim_{T\to\infty}\inf_{m_T(\sigma)\ge m}\var_{W\mu} A_\sigma
     &=\kappa m^2,\\
 \lim_{T\to\infty}\sup_{m_T(\sigma)\le m}\var_{W\mu} A_\sigma
     &=M(m)=C_0\sqrt m+O(m^{2/3}),
\end{align*}
where the constants are as in \eqref{eq:constants}. Moreover, uniformly
for $T\ge2$ and $0<m\le1$,
\begin{equation}\label{eq:extmoving}
 \sup_{m_T(\sigma)\le m} I_T(\sigma)
    =C_0\sqrt m+O(m^{2/3}+T^{-1}).
\end{equation}
\end{theorem}

The error in \eqref{eq:variance} is absolute. In particular
\eqref{eq:extmoving} is an estimate for the geometric integral when
$m$ varies, and we take $T\to\infty$ first in the two variance formulas.

\subsection{The lower bound}
By \eqref{eq:variance} we need only consider $I_T$.
The sum of two independent uniform unit vectors has length
distributed as $2|\cos(\theta/2)|$ for uniform $\theta$. Thus
\[
 \mathcal I(\tau)=\frac4\pi\int_0^2\int_{S^1}
 |\widehat\tau(su)|^2\dd\omega(u)\frac{\dd s}{\sqrt{4-s^2}} .
\]
If $\tau$ is supported on the closed unit disc, the angular mean is at least
$(\int J_0(s|x|)\dd\tau(x))^2\ge J_0(s)^2$, since $J_0$ is
positive and decreasing on $[0,2]$. Equality holds for $\tau=\omega$.
Restrict both points to any ball of radius $1/T$ of positive mass
and normalize the restriction to a probability measure. In scaled
normal coordinates distances have relative error $O(T^{-2})$.
Taking the supremum over the balls gives
$I_T(\sigma)\ge m_T(\sigma)^2(\kappa-O(T^{-2}))$.
For the reverse bound put mass $m$ uniformly on a circle of radius
$(1-T^{-1})/T$ and divide the rest equally among $\lceil T\rceil$
points at mutual distances and distances from the circle at least one.
These points contribute $O(T^{-1})$.

\subsection{Passage to the plane}
We have $|k(s)|+|k'(s)|\ll(1+s)^{-1}$. Put $h=T^{-1/3}$.
Partition $\HH$ into cells of diameter $O(h)$ so that pairs in
different cells contribute $O(1/(Th))$ to $I_T$. Indeed in the
coordinates $x+ie^t$ use a randomly shifted grid of step $h$ in
$t$, and in a strip starting at $t_0$ a randomly shifted grid of
step $e^{t_0}h$ in $x$. Points at distance $r<h$ are separated
with probability $O(r/h)$ since in the same strip
$|x-x'|\ll e^{t_0}r$. The assertion follows by averaging.

In each cell use normal coordinates about one of its points,
dilated by $T(1+Ch^2)$. For $C$ sufficiently large, the preimage
in the cell of any unit ball lies in a ball of radius $1/T$,
by the metric $dr^2+\sinh^2r\,d\theta^2$ on the enlarged patch.
Translate the images to mutual distances greater than two. The
new cross terms are nonnegative and the change in the kernel
within cells is $O(h^2)$ by the derivative bound. This proves
$\sup_{m_T\le m} I_T\le M(m)+O(T^{-2/3})$. Conversely, push any
admissible $\tau$ to $\HH$ by $x\mapsto\exp_o(x/T)$. The inverse
is $T$-Lipschitz, so the measure remains admissible, and its energy
tends to $\mathcal I(\tau)$ by dominated convergence.

\subsection{The oscillatory integral}
Assume $m_T(\sigma)\le m$. Put $a(r)=4\pi\sinh^2(r/2)$, and $q(z)=\sigma(B(z,1/T))/a(1/T)$.
Then $\int q\dd A=1$ and $\|q\|_2^2\le\|q\|_\infty\ll mT^2$.
We claim that
\begin{equation}\label{eq:extRiesz}
 I_T(\sigma)=\frac{2}{\pi T}
 \iint\frac{q(z)q(w)}{d(z,w)}\dd A(z)\dd A(w)+O(m^{2/3}+T^{-1}).
\end{equation}
Write $D=Td(z,w)$ and $P(s)=\sin(2s)/s$. For $4\le D\le 2T$,
\[
 k(D)=\frac2\pi\left(D^{-1}+P(D)\right)+O(D^{-2}).
\]
Move $z,w$ independently and uniformly in their $1/T$-balls.
The new scaled distance is $D'=D+u_1+v_1+O(D^{-1})$ in scaled
normal coordinates with axes along the distance gradients. This
follows from the cosine rule, which bounds the distance Hessian
by $O(1/d(z,w))$ here. The two disc densities are
$(1+O(T^{-2}))/\pi$. Thus $1/D'$ and $P(D')$ have means
$1/D$ and $J_1(2)^2P(D)$ up to $O(D^{-2})$, since the disc
average of $e^{2iu_1}$ is $J_1(2)\ne0$.

A covering by $1/T$-balls gives $\sigma\{w:D\le s\}\ll
\min(1,ms^2)$ for $1\le s\le 2T$. Thus the integrated error from
$4\le D\le2T$ is at most a constant times
\[
 \sum_{\substack{4\le s\le 2T\\s\ {\rm dyadic}}}
     \frac{\min(1,ms^2)}{s^2}
 \ll m\log(2/m)\ll m^{2/3},
\]
on splitting the sum at $s=m^{-1/2}$.

For $D<4$ the original kernel is bounded, so this range costs $O(m)$.
We must also bound the average of $1/D'$ here, since $\sigma$ may
have atoms. Let $z',w'$ be the displaced points. After averaging over
$z,w$ their joint law is $q(z')q(w')\dd A(z')\dd A(w')$. Since
$D<4$ implies $D'<6$, positivity allows us to drop the restriction
on the original pair after imposing $D'<6$. Writing $\E_{z,w}$ for
expectation over the two displacements, we obtain
\begin{align*}
 \iint_{D<4}\E_{z,w}\!\left[\frac1{D'}\right]\dd\sigma(z)\dd\sigma(w)
 &\le\iint_{D'<6}\frac{q(z')q(w')}{T d(z',w')}\dd A(z')\dd A(w')\\
 &\le\sup_{z'}\int_{d(z',w')<6/T}
               \frac{q(w')}{T d(z',w')}\dd A(w')\\
 &\le\frac{2\pi\|q\|_\infty}{T}
       \int_0^{6/T}\frac{\sinh u}{u}\dd u
 \ll m.
\end{align*}
Here we used polar coordinates about $z'$ and
$\|q\|_\infty\ll mT^2$. The same bound holds for $|P(D')|$.
In the other tail $D>2T$,
we have $D'\ge D-2\ge D/2$ and all three kernels are $O(T^{-1})$.

Consequently the difference in \eqref{eq:extRiesz}, up to the
errors just estimated, is
\[
 \frac{2}{\pi J_1(2)^2}\iint P(Td(z,w))q(z)q(w)\dd A(z)\dd A(w).
\]
Distances below $1/T$ cost $O(m)$ by the density bound, and those
above one cost $O(T^{-1})$. We use a smooth dyadic partition in
the remaining range, allowing overlap with these two tails.

For $T^{-1}\le r\le1$ and $\chi\in C_c^\infty((1/2,2))$, the
operator with kernel $\chi(d/r)e^{2iTd}/(Td)$, $d=d(z,w)$, has $L^2$ norm
$\ll r^2(Tr)^{-3/2}$. Indeed use smooth partitions of unity on balls of radius
$cr$ with bounded overlap and bounded derivatives after scaling by
$r$, with $c$ a small constant.
Each ball meets only $O(1)$ relevant partners. In normal coordinates
scaled by $r$, remove the factor $r^2/(Tr)$. The amplitude has
bounded derivatives and the phase is $2Tr$ times $\phi=d/r$.
In transverse coordinates $x,y$ perpendicular to the joining
geodesic we have $|\phi_{xy}|=r/\sinh d$ at the centres by the
cosine rule. This stays bounded below on the patches for small $c$,
with all derivatives uniformly bounded by smooth rescaling away
from the diagonal. Fix the longitudinal coordinates. The kernel
of the one-dimensional operator times its adjoint is
$\ll(1+Tr|x-x'|)^{-2}$ by two integrations by parts in $y$.
Schur's test and integration in the fixed coordinates give the
claimed bound. Each dyadic interval thus contributes
\[
 \ll\min\{(Tr)^{-1},r^2(Tr)^{-3/2}\|q\|_2^2\}
 \ll\min\{(Tr)^{-1},m(Tr)^{1/2}\}.
\]
Splitting at $Tr=m^{-2/3}$ proves \eqref{eq:extRiesz}.

\subsection{The extremal disc}
Suppose $m\ge T^{-2}$ and choose $\rho$ by $a(\rho)=a(1/T)/m$.
By hyperbolic rearrangement \cite[Theorem~2]{BR} the integral in
\eqref{eq:extRiesz} cannot decrease upon symmetric decreasing rearrangement
of $q$. One may first truncate the kernel by $\min(n,1/d)$
and then use monotone convergence. The potential of the rearranged
density is radial decreasing, by pairing points
reflected in a perpendicular bisector. Since $q\le1/a(\rho)$,
moving each factor in turn into the disc of radius $\rho$ gives
an upper bound with $q_0=\mathbf1_{B(o,\rho)}/a(\rho)$ in both
places. Here $\rho=R(1+O(R^2))$, $R=1/(T\sqrt m)$. By normal
coordinates this integral equals
\[
 \frac{1+O(R^2)}{\pi^2 R}
 \iint_{|x|,|y|\le1}\frac{\dd x\dd y}{|x-y|}
 =\frac{16}{3\pi R}(1+O(R^2)),
\]
since the overlap area of two unit discs at distance $s$ integrates
to $8/3$ over $0\le s\le2$. Conversely take $\sigma=q_0\dd A$.
Smoothing changes $q_0$ only in a boundary strip of relative area
$O(1/(T\rho))$. Both potentials are $O(1/\rho)$ by splitting
at $\rho$, so this costs $O(m)$ in \eqref{eq:extRiesz}.
Since $\sqrt m\,R^2\le1/T$, this proves \eqref{eq:extmoving}.
Smaller $m$ follow by monotonicity. Letting $T\to\infty$ gives
the stated estimate for $M(m)$ and completes the proof of
Theorem~\ref{thm:extrema}.

\section{Balls and rectangles}\label{sec:sets}

\subsection{Proof of Theorem~\ref{thm:balls}}
For $B_R$, Theorem~\ref{thm:criterion} gives the threshold,
and \eqref{eq:variance} in normal coordinates gives \eqref{eq:balls-var}.
For $0\le s\le2$ write
$H(s)=2\arccos(s/2)-s\sqrt{4-s^2}/2$ for the overlap area of two
unit discs at distance $s$. Then
\[
 \mathcal V(c)=\frac4\pi\int_0^2 H(s)J_0(cs)^2s\dd s .
\]
This is positive for all $c$. For $c\ge2$ use
$J_0(x)^2=(1+\sin(2x))/(\pi x)+O(x^{-2})$ on $s\ge1/c$, $x=cs$.
The omitted interval costs $O(c^{-2})$. Since $H'=-\sqrt{4-s^2}$
and $\int_0^2 H(s)\dd s=8/3$, integration by parts in the sine
term gives $\mathcal V(c)=C_0/c+O(c^{-2}\log c)$.

Let $d_R(z)$ be the probability area of a metric ball in $X$, and
$b_R=6(\cosh R-1)$ the corresponding area upstairs. Then $d_R/b_R$
is decreasing, since each ray in a Dirichlet domain about the centre
meets it in an initial interval. Thus on bounded ranges of $R$,
\begin{equation}\label{eq:doubling}
 d_{2R}\ll d_R,\qquad d_{R+r}-d_{R-r}\ll(r/R)d_R\quad(0<2r\le R).
\end{equation}
For nonnegative $U$ we have $B_RU\ll A_RU$. Indeed, the number of
lifts of $w$ in the disc about $\tilde z$, times $d_R(w)$, is at most
$b_{2R}$, by intersecting the $R$-discs about these lifts with
their disjoint Dirichlet domains. Also $d_R(w)\asymp d_R(z)$ there.
Integrating in the centre and applying the maximal inequality give
\[
 \sup_{0<R\le4}\|M_R U\|_1\ll\|U\|_1,\qquad
 \left\|\sup_{0<R\le2} M_R|U|\right\|_2\ll\|U\|_2 .
\]
For the latter, fivefold dilations of disjoint balls cover the level
set for $A_R$. By \eqref{eq:doubling} this gives weak type $(1,1)$,
and interpolation gives the bound.

As $R\to0$ the two averages agree eventually on every compact
subset of the regular part. On the complement $E$, Jensen's
inequality and the first bound above give
$\int_E|M_RF|^2\dd\nu\ll\int_{E^{+R}}|F|^2\dd\nu$, where $E^{+R}$
is its $R$-neighbourhood. By \eqref{eq:ui} we may make this arbitrarily
small by deleting only a high cusp neighbourhood and small discs at
the elliptic points. Thus $\|(A_R-B_R)F\|_2=o(1)$ for $R\to0$.
This gives the critical variance and necessity for $A_R$.

For $0<2r\le R_0\le1$ we claim
\begin{equation}\label{eq:smooth}
 \left\|\sup_{R_0\le R\le1}|M_RU|\right\|_2
 \ll\|B_rU\|_2+(r/R_0)^{1/2}\|U\|_2 .
\end{equation}
The maximal inequality treats $M_R B_r U$. For the remainder
move $1-B_r$ by self-adjointness onto the indicator of the metric
ball, or work upstairs for $B_R$. The resulting function is bounded
by one and supported on the shell of radii $R-r,R+r$. Thus by
Cauchy's inequality and \eqref{eq:doubling},
\[
 |M_R(1-B_r)U|^2\ll(r/R)M_{2R}(|U|^2)
       \ll (r/R_j)M_{4R_j}(|U|^2)
\]
for $R_j=2^jR_0\le R\le\min(2R_j,1)$. Integrate and sum over $j\ge0$.
Taking $U=F$, $r=\sqrt{R_0/T}$ in \eqref{eq:smooth}, we have
$Tr\to\infty$ and $r/R_0\to0$. Theorem~\ref{thm:criterion} proves
\eqref{eq:balls-max}.

\subsection{Products of translates}\label{sec:prod}
Let $\Omega$ be a frame patch in the regular part of $X$ and fix
a real $\chi\in C_c^\infty(\Omega)$. For fixed $v,w\in\R^2$ put
\[
 U=\chi(f_v f_w-K(v-w))
\]
on $\Omega$ and extend $U$ by zero. In particular $\|U\|_2\ll1$
by \eqref{eq:ell}. For fixed $c>0$, Theorem~\ref{thm:local} gives,
with $d_0=v-w$,
\[
 \lim_{T\to\infty}\|B_{c/T}U\|_2^2
 =\frac{\|\chi\|_2^2}{\pi^2}\iint_{D^2}
    \{K(a)^2+K(a+d_0)K(a-d_0)\}\dd x\dd y,\qquad a=c(x-y).
\]
Indeed, for all large $T$ the centres contributing to the integral
lie in a fixed compact subset of $\Omega$. On expanding the square
the four displacements in scaled coordinates are
\[
 cx+v,\quad cx+w,\quad cy+v,\quad cy+w
\]
up to $O_c(T^{-1})$, admissible by \eqref{eq:ell}. Replacing the
two cutoffs by their values at the centre also costs $O_c(T^{-1})$.
The pairing of the first two and the last two factors contributes
$K(d_0)^2$, which cancels upon centring. The other two pairings
give the displayed formula.

Let $E$ be a compact subset of $\Omega$ on a neighbourhood of which
$\chi=1$. Choose $0<R_*\le1$ so small that $\chi=1$ on the
$R_*$-neighbourhood of $E$. If $TR_0\to\infty$ and $R_0\le R_*$,
we may take $r=c/T$ in \eqref{eq:smooth} for any fixed $c$ and all
large $T$. Thus
\[
 \limsup_{T\to\infty}
 \left\|\sup_{R_0\le R\le R_*}
       |M_R(f_vf_w)-K(v-w)|\right\|_{L^2(E)}
 \ll \limsup_{T\to\infty}\|B_{c/T}U\|_2 .
\]
Letting $c\to\infty$ gives zero by dominated convergence, since the
integrand above tends to zero for $x\ne y$. The same holds after
fixed derivatives in $v,w$ inside the absolute value. Indeed, finite
differences of fixed step $\delta$ give the assertion with an error
$O(\delta)$ by Taylor's formula, \eqref{eq:ell} for the next derivatives
and the maximal inequality. We then let $\delta\to0$.

\subsection{Geodesic segments and rectangles}
Let $\Phi_t$ be geodesic flow on $Y$ and $\Psi_s$ its conjugate by
a right angle rotation. Choose a lift of $g$ to $G$ and use Fermi
coordinates on $\HH$ along the resulting oriented geodesic. The
base point of the lifted frame $\Psi_s\Phi_tg$ has coordinates
$(t,s)$, in which the metric is $ds^2+\cosh^2s\,dt^2$.
On a rectangle $|t|\le L/2$, $|s|\le b/2$ with $0<L\le1$ and
$0\le b\le L$, use normalized area, or arclength if $b=0$.
We count multiplicities upon projection to $X$.

The distance in $\HH$ between $(t,s)$ and $(t',s')$ is at least
$|t-t'|$, by integrating the line element along any joining curve.
Thus a disc of radius $1/T$ projects onto a $t$-interval of length
at most $2/T$. Since the marginal in $t$ is uniform, the concentration
is at most $2/(TL)$. If $TL$ is bounded the rectangle is covered by
a bounded number of discs of radius $1/T$. Thus $TL\to\infty$ is
necessary and sufficient for convergence in probability.

For $b>0$ the probability measure in these coordinates is
\[
 \frac{\dd t}{L}\,\frac{\cosh s\dd s}{2\sinh(b/2)}
 \qquad (|t|\le L/2,\ |s|\le b/2).
\]
If $TL\to a<\infty$ and $Tb\to d$, rescaling each side to unit
length gives uniform measure in the limit. The absolute difference
of two independent uniform coordinates has density $2(1-u)$ on
$[0,1]$. Hence for any fixed bounded probability density $W$,
\eqref{eq:variance} gives the limiting variance
\begin{equation}\label{eq:rect}
 \mathcal W(a,d)=8\int_0^1\int_0^1(1-u)(1-v)
          J_0\big(\sqrt{a^2u^2+d^2v^2}\big)^2\dd u\dd v .
\end{equation}
For a segment the same formula holds with $d=0$.
Uniformly for $a\ge2$ and $0\le d\le a$ this is
$4(\pi a)^{-1}\log(a/(1+d))+O(a^{-1})$. Indeed put $x=au$,
$y=dv$. In the $x$-integral the range $x\le\max(1,y)$ costs
$O(1)$. On the rest use the expansion above at $r=\sqrt{x^2+y^2}$.
The sine term integrates to $O(1)$ by the first derivative test,
and replacing $1/r$ by $1/x$ costs $O(1)$. Finally
$0\le\log((1+d)/(1+dv))\le-\log v$.

\subsection{A maximal estimate}
Put $I=[-1/2,1/2]$ and fix $M>1$. For $B_T\ge0$ let $\mathcal Q_T$
be the probability densities on $I^2$ satisfying
\[
 0\le q\le M,\qquad \int_I\operatorname{Var}_{x\in I}q(x,y)\dd y\le B_T ,
\]
with total variation taken in $x$ only. For $0<L_0\le1$ put
\[
 \mathcal M_T(g)=\sup_{\substack{L_0\le L\le1,\ 0\le b\le L\\q\in\mathcal Q_T}}
 \left|\int_{I^2} q(x,y)F(\Psi_{by}\Phi_{Lx}g)\dd x\dd y\right| .
\]
We regard $F$ as a function on frames. Continuity in $L,b$ and in
the $L^1$ norm of $q$ allows a countable supremum.

\begin{theorem}\label{thm:rectangles}
For any fixed probability density $W\in L^1(Y)$,
\[
 \mathcal M_T\xrightarrow{\PP_W}0
    \quad\Longleftrightarrow\quad \frac{1+B_T}{TL_0}\longrightarrow0 .
\]
For bounded $W$ these are equivalent to convergence in $L^2(W\dd\mu)$.
\end{theorem}

\begin{proof}
Let $M_\Phi,M_\Psi$ denote the centred maximal operators on absolute
values along the two flows for lengths at most four, including the
pointwise absolute value at length zero. They are bounded on $L^2(\mu)$ by
applying the ordinary maximal inequality on each orbit on $[-3,3]$,
integrating over $[-1,1]$ and using invariance.

For sufficiency it is enough to prove convergence in $L^2(\mu)$,
by boundedness of $W$ for the weighted $L^2$ assertion and absolute
continuity for convergence in probability. Fix $c\ge2$ and put $r=c/T$,
\[
 H_s(g)=r^{-1}\int_{rI}F(\Psi_s\Phi_t g)\dd t,\qquad
 G_r(g)=\sup_{0\le b\le1}\int_I|H_{by}(g)|\dd y .
\]
Replace the integrand $F$ by $H_{by}(\Phi_{Lx}g)$. This convolves
the zero extension of $q$ in $x$ with normalized measure on $(r/L)I$.
By translation of functions of bounded variation the $L^1$ change is
at most $(B_T+2M)r/(4L_0)$, including the two endpoint jumps.
On $|F|\le K$ we lose at most $K$ times this bound. On the complement
we lose at most $4M M_\Phi M_\Psi(|F|\mathbf1_{|F|>K})$ since
$r\le L_0$ eventually. Thus \eqref{eq:ui} makes the error $o(1)$
in $L^2$ on letting $T$ and then $K$ tend to infinity.

The smoothed supremum is at most $M M_\Phi G_r$. Uniformly for
$|s|\le1$, the distance bound and \eqref{eq:cov} give
\[
 \|H_s\|_2^2\ll r^{-2}\iint_{(rI)^2}\frac{\dd t\dd t'}{1+T|t-t'|}
            +o(1)\ll\frac{\log(2c)}c+o(1).
\]
For $\delta\le b\le1$ each average in $G_r$ is at most twice the
one at the upper endpoint of its dyadic interval. Bounding the
square of the maximum by the sum of the squares costs a factor
$O(\log(2/\delta))$ in the last estimate. For $b\le\delta$ use
$\|H_s-H_0\circ\Psi_s\|_2\ll c|s|$ by \eqref{eq:lip}, since the
base points of $\Psi_s\Phi_t$ and $\Phi_t\Psi_s$ are at distance
$O(|st|)$ by smoothness and agreement on both axes. Summing the
absolute error averages at $b=2^{-j}\delta$ costs $O(c\delta)$
in $L^2$. The rest is bounded by $M_\Psi H_0$. Take $\delta=c^{-2}$
and then let $c\to\infty$.

For necessity, condition on a set $\{W\ge a\}$ of positive
measure as in the proof of Theorem~\ref{thm:criterion}. Thus we may
suppose that $W$ is bounded. Taking $q=1$, $b=0$ and $L=L_0$
gives $TL_0\to\infty$. Suppose $B_T\ge\eta TL_0$ along a
subsequence, with $\eta>0$. Fix $0<\alpha<\min(1,M-1)/2$ and
divide $I$ into $N=\lfloor\eta TL_0/(4\alpha)\rfloor$ equal
intervals $I_j$. For each of the $2^N$ choices of signs put
\[
 \bar\epsilon=N^{-1}\sum_j\epsilon_j,\qquad
 q_\epsilon(x,y)=1+\alpha(\epsilon_j-\bar\epsilon)
       \quad(x\in I_j).
\]
These densities are admissible since their variation is at most
$2\alpha N$. With $b=0$ and $L=L_0$ let $\mathcal S_T$ be the
resulting family of measures on the segment. Write
\[
 X_j=N\int_{I_j}F(\Phi_{L_0x}g)\dd x,\qquad
 \overline X=N^{-1}\sum_jX_j,\qquad
 Z_T=\max_{\sigma\in\mathcal S_T}|A_\sigma-1|.
\]
Taking all signs equal gives $|\overline X|\le Z_T$. On choosing
$\epsilon_j=\operatorname{sgn}X_j$ (either sign at zero), we find
\[
 \frac{\alpha}{N}\sum_j|X_j|
 \le Z_T+|1-\alpha\bar\epsilon|\,|\overline X|
 \le (2+\alpha)Z_T.
\]
Since $TL_0/N\to4\alpha/\eta$, \eqref{eq:cov} and \eqref{eq:rect}
give $\E_W X_j^2\to\mathcal W(4\alpha/\eta,0)>0$ uniformly in $j$.
The $X_j^2$ are uniformly integrable by \eqref{eq:ui} and Jensen's
inequality. Hence
\[
 \E_W X_j^2\le K\E_W|X_j|+\E_W[X_j^2\mathbf1_{|X_j|>K}]
\]
gives $\liminf_T\min_j\E_W|X_j|>0$ on taking $K$ sufficiently large.
Thus $\liminf_T\E_W Z_T>0$. Since $Z_T\le\mathcal M_T\le
M M_\Phi M_\Psi F$ is bounded in $L^2(W\dd\mu)$, Cauchy's inequality
gives $\liminf_T\PP_W(Z_T>c)>0$ for some $c>0$, a contradiction.
\end{proof}

This example distinguishes the two orders of taking the maximum
and the mean. For $TL_0\to\infty$ and $B_T=\eta TL_0$, the same
finite families satisfy
\[
 \sup_{\sigma\in\mathcal S_T}\E_W|A_\sigma-1|^2=o(1),
 \qquad
 \liminf_{T\to\infty}\PP_W\bigg(
       \max_{\sigma\in\mathcal S_T}|A_\sigma-1|>c\bigg)>0
\]
for each fixed bounded probability density $W$ and some $c>0$.
The first assertion follows from Theorem~\ref{thm:criterion},
since $m_T(\sigma)\le2M/(TL_0)$.

For normalized area we may allow either side to be the longer one,
with $L_0\le\max(L,b)\le1$. The case $b\le L$ follows with
$M=2$, $B_T=0$. For $b\ge L_0$ apply $M_\Phi$ to the supremum of
the normal averages with weight proportional to $\cosh s$.
Smoothing along $\Psi$ at length $r=\sqrt{L_0/T}$ as above changes
these kernels in $L^1$ by $O(r/L_0)$ uniformly, by their variation
$O(1/b)$. The same truncation at $K$ applies. The smoothed term
is bounded by a constant times $M_\Phi M_\Psi$ applied to the
length $r$ segment average of $F$ along $\Psi$, whose $L^2$ norm
tends to zero by Theorem~\ref{thm:criterion} when $TL_0\to\infty$.

\section{Hecke correlations and central values}\label{sec:hecke}

\subsection{The Hecke factor}
Scale the upper triangular matrices in \eqref{eq:Hnormal} to determinant
one and let them act on frames by left multiplication. Right
multiplication by $\Gamma$ permutes their left cosets, so the sum
defines $T_m$ on $Y$. We take the corresponding list of maps in
Theorem~\ref{thm:local}, together with the identity.

For an integral matrix $\gamma$ with relatively prime entries and
determinant $r>0$ the integral of $f(\gamma z)f(z)$ on a common
cover depends only on $r$. Indeed the primitive matrices form one
double coset by Smith normal form. Left multiplication by $\Gamma$
does not affect the integrand, and right multiplication amounts to
a change of variables, passing to a common refinement if necessary.
Write $c'_r$ for the integral. Grouping the matrices of determinant
$m$ according to the gcd $e$ of their entries gives
\[
 \sum_{e^2\mid m}D_{m/e^2}=\sum_{d\mid m}d,\qquad
 \sum_{e^2\mid m}D_{m/e^2}c'_{m/e^2}=\sqrt m\,\lambda_f(m),
\]
where $D_r$ counts the primitive left cosets. Inversion gives
\eqref{eq:Hcr} and $c'_r=c_r(f)$. In particular $|c_r(f)|\le1$.

Let $D_\tau$ be as in Section~\ref{sec:criteria}, with $\|\tau\|_{\TV}$
bounded. For fixed $m$ and bounded probability density $W$ on $Y$,
summing \eqref{eq:cov} with one branch fixed at the identity gives
\begin{equation}\label{eq:mixed}
 \E_W\big[(T_m D_\tau)\overline{D_\tau}\big]
          = C_m(f)I_T(\tau)+o(1)
\end{equation}
uniformly in $\tau$. To compute the square, first observe that
$\E_W |T_mD_\tau|^2=\E_1|T_mD_\tau|^2+o(1)$ by applying \eqref{eq:cov}
with weight $W-1$ to every pair of branches. Self-adjointness and
the Hecke relations now give
\[
 \E_W |T_mD_\tau|^2
  =\sum_{e\mid m}\langle T_{m^2/e^2}D_\tau,D_\tau\rangle_Y+o(1)
  =\sum_{e\mid m}C_{m^2/e^2}(f) I_T(\tau)+o(1).
\]
The identities on frames follow from the same double coset
multiplication as on $X$, with inversion preserving each primitive
double coset. This proves \eqref{eq:joint}.

For fixed $m$ put
\[
 b_m(f)=\frac{\sum_{e\mid m}C_{m^2/e^2}(f)}{(T_m1)^2},\qquad
 T_m1=m^{-1/2}\sum_{d\mid m}d.
\]
For instance $b_p(f)=(1+p\,c_{p^2}(f)^2)/(p+1)$. The term $e=m$
and the bound $|c_r(f)|\le1$ give $(T_m1)^{-2}\le b_m(f)\ll_m1$.

For fixed bounded $W$, \eqref{eq:mean} gives
$\E_W[T_m A_\sigma/(T_m1)]=1+o_{m,W}(1)$. Dividing \eqref{eq:joint}
by $(T_m1)^2$ and subtracting the square of this error, we obtain,
uniformly in $\sigma$,
\[
 \frac{1}{b_m(f)}\var_{W\mu}\left(\frac{T_m A_\sigma}{T_m1}\right)
 =I_T(\sigma)+o_{m,W}(1).
\]
Thus the limiting infimum under $m_T(\sigma)\ge a$ and supremum
under $m_T(\sigma)\le a$ of the left hand side are $\kappa a^2$
and $M(a)$, respectively, for fixed $0<a\le1$, by
Theorem~\ref{thm:extrema}. Since there are only finitely many
branches, \eqref{eq:ui} again gives uniform integrability of the
squares. The criteria of Theorem~\ref{thm:criterion} and
\eqref{eq:signed} therefore hold after normalized Hecke averaging,
also for $L^1$ densities by conditioning.

\subsection{The spectral measure}
Let $P_r$ denote circular averaging at radius $r$ on the universal
cover. Averaging over the frame angle in \eqref{eq:cov}, with one
point at the origin of the frame and the other at distance $r$, gives
\begin{equation}\label{eq:circ}
 \langle T_mP_r F,F\rangle=2 C_m(f)J_0(Tr)^2+o_m(1)
\end{equation}
uniformly for $r\ge0$. Write
\[
 \rho_{T,m}(E)=\langle T_m\mathbf1_E(\sqrt\Delta/T)F,F\rangle,\qquad
 \rho_T=\rho_{T,1}.
\]
Each branch lifts isometrically to the common cover and intertwines
the Laplacians. Hence $T_m$ commutes with $\Delta$ and has norm
at most $T_m1$, so
$|\rho_{T,m}|\le(T_m1)\rho_T$. The masses of $\rho_T$ tend to two
by \eqref{eq:Zhu}, and its second moments are
$T^{-2}\|\nabla F\|_2^2=O(1)$ by \eqref{eq:lip}. In particular, the total
variations of the $\rho_{T,m}$ are tight for fixed $m$.

At eigenvalue $T^2s^2$ the multiplier $q(b)$ of $P_{b/T}$ satisfies
\[
 q(0)=1,\qquad q'(b)=-s^2\int_0^b
              \frac{\sinh(t/T)}{\sinh(b/T)}q(t)\dd t ,
\]
by integrating the eigenvalue equation in polar coordinates.
This applies also to Eisenstein series. The energy
$q^2+(q'/s)^2$ is decreasing for $s>0$, and $q=1$ for $s=0$.
Replacing the quotient by $t/b$ gives the equation for $J_0(bs)$,
so $q(b)\to J_0(bs)$ locally uniformly in $b,s$ by Gronwall's inequality.
Consequently \eqref{eq:circ} for $m=1$ determines the limit
\begin{equation}\label{eq:rho}
 \dd\rho_T(s)\longrightarrow
 \dd\rho(s)=\frac{4\mathbf1_{(0,2)}(s)}{\pi\sqrt{4-s^2}}\dd s .
\end{equation}
Indeed its transform against $J_0(bs)$ is $2J_0(b)^2$, that of
twice the distribution of $|u+u'|$ for independent uniform directions.
Uniqueness follows from Fourier uniqueness on $\R^2$ after distributing
each radius uniformly in angle. Applying the same argument to
$\rho_{T,m}-C_m(f)\rho_T$ gives, for bounded continuous $h$,
\begin{equation}\label{eq:Hfull}
 \langle T_m h(\sqrt\Delta/T)F,F\rangle
   =C_m(f)\int h\dd\rho+o_{m,h}(1).
\end{equation}

This calculation gives a related spectral limit for the product
$U=\chi(f_v f_w-K(v-w))$ in Section~\ref{sec:prod}, with the same
real cutoff $\chi\in C_c^\infty(\Omega)$.
The spectral measure of $U$ for $\sqrt\Delta/T$ tends to the image
under $(u,u')\mapsto|u+u'|$ of
\[
 \|\chi\|_2^2\{1+\cos((u-u')\cdot(v-w))\}\dd\omega(u)\dd\omega(u').
\]
Indeed \eqref{eq:ell} and H\"older give
$\|U\|_2+T^{-1}\|\nabla U\|_2\ll1$, so there is tightness.
The limiting circular correlation is the average over $e\in S^1$
of $\|\chi\|_2^2\{K(be)^2+K(be+v-w)K(be-v+w)\}$ by
Theorem~\ref{thm:local}. Expanding the two factors as circle
integrals gives the asserted measure.

\subsection{The continuous spectrum}
Write $\rho_T^{\rm cont}$ for the continuous part of the spectral
expansion of $\rho_T$. Since $F$ is even and has mean zero,
\eqref{eq:Hfull} gives Theorem~\ref{thm:hecke} once we show that
$\rho_T^{\rm cont}$ has mass $o(1)$. Indeed, its contribution in
absolute value is at most $(T_m1)\|h\|_\infty$ times this mass.

Fix $0<a'<a<b<b'<2$. In the continuous spectrum the scaled
frequency is $s=\sqrt{1/4+t^2}/T$. Thus $a\le s\le b$ implies
$a'T\le|t|\le b'T$ for large $T$. By the Eisenstein period formula
and Stirling's formula \cite[(1.7)--(1.8)]{HKLp},
\begin{equation}\label{eq:Heisint}
 \rho_T^{\rm cont}([a,b])
 \ll_{a',b',\eps} T^{-2+\eps}
 \int_{a'T}^{b'T}|\zeta(1/2+it)L(1/2+it,\Ad f)|^2\dd t .
\end{equation}
Here the archimedean weight is of order
$1/(t\sqrt{4T^2-t^2})\asymp T^{-2}$ on the interval of integration.
We used $L(1,\Ad f)^{-1}\ll_\eps T^\eps$ and
$|\zeta(1+2it)|^{-1}\ll\log T$, by \cite[Theorem~0.2]{HL}
and \cite[Sect.~3.11]{Titch}, respectively.

On each of the $O_{a',b'}(1)$ dyadic intervals $[U,2U]$ needed
here, $U\asymp T$ and Humphries and Khan \cite[Lemma~6.4]{HKLp}
give
\[
 \int_U^{2U}|L(1/2+it,\Ad f)|^2\dd t\ll_\eps T^{3/2+\eps}.
\]
The Weyl bound $|\zeta(1/2+it)|\ll_\eps T^{1/6+\eps}$
\cite[Sect.~5.5]{Titch} now gives
$\rho_T^{\rm cont}([a,b])\ll_{a,b,\eps}T^{-1/6+\eps}$.
By positivity and weak convergence in \eqref{eq:rho},
\[
 \limsup_{T\to\infty}\rho_T^{\rm cont}([0,\infty))
 \le \rho\big([0,a]\cup[b,\infty)\big)\ll a+\sqrt{2-b}.
\]
Letting $a\downarrow0$ and $b\uparrow2$ proves the theorem.

\subsection{Proof of Corollary~\ref{cor:nv}}
We first prove \eqref{eq:periodmass}. Consider the measures
\[
 \xi_T=\sum_{j\ {\rm even}}|\langle f^2,u_j\rangle|^2
 \delta_{(\sqrt{\lambda_j}/T,\,(\lambda_j(p))_{p\in S})}.
\]
Their first marginals converge to $\rho$ by Theorem~\ref{thm:hecke}.
The remaining coordinates lie in a fixed compact box by Kim--Sarnak
\cite[Appendix~2]{KS}. From any subsequence we may thus extract one
on which $\xi_T\to\xi$ weakly and
$C_{p^k}(f)\to a_{p,k}$ for all $p\in S$ and $k\ge0$. In fact, with
$\theta=7/64$, the bound $|\lambda_f(p^k)|\le(k+1)p^{k\theta}$ gives
\[
 |c_{p^k}(f)|\ll(k+1)p^{(-1/2+\theta)k},\qquad
 C_{p^k}(f)\ll(k+1)^2p^{(-1/2+2\theta)k}
\]
by summing a geometric progression in the definition of $C_m(f)$.

Let $P_k$ be the polynomial defined by
$P_k(2\cos v)=\sin((k+1)v)/\sin v$ for $0<v<\pi$. The Hecke relations give
$P_k(\lambda_j(p))=\lambda_j(p^k)$, and the $P_k$ are orthonormal
for $d\beta(y)=(2\pi)^{-1}\sqrt{4-y^2}\,dy$ on $[-2,2]$ by the
substitution $y=2\cos v$. Put
\[
 B_p(y)=\sum_{k\ge0}a_{p,k}P_k(y).
\]
This series is analytic in a neighbourhood of $[-2,2]$. Indeed
$P_k(z+z^{-1})=\sum_{\ell=0}^kz^{k-2\ell}$, so the series converges
normally on the image of $r^{-1}<|z|<r$ for $1<r<p^{1/2-2\theta}$.

Theorem~\ref{thm:hecke} and multiplicativity of $C_m(f)$ now give
\[
 \dd\xi=\dd\rho(s)\prod_{p\in S} B_p(y_p)\dd\beta(y_p).
\]
Both sides integrate $h(s)\prod_pP_{k_p}(y_p)$ to
$(\int h\dd\rho)\prod_p a_{p,k_p}$. Polynomial approximation on the
full compact box proves the identity, even if some of the original
eigenvalues lie outside $[-2,2]$. Each factor $B_p\dd\beta$ has mass
one since $a_{p,0}=1$, and is positive as a marginal of $\xi/2$.
By analyticity it charges every open subinterval of $(-2,2)$.

Thus every subsequential limit gives positive mass to the open set
$J\times\prod_{p\in S} I_p$. Taking a subsequence realizing the
lower limit and then a weakly convergent subsequence, we obtain
\eqref{eq:periodmass} by the open set inequality.

To prove \eqref{eq:nonvanishing}, fix a nonempty open interval
$J'$ with $\overline{J'}\subset J$.
For even $u_j$ the Watson--Ichino
formula \cite[(1.17)]{HK} gives
\begin{equation}\label{eq:watson}
 |\langle f^2,u_j\rangle|^2
 =\frac{\pi}{24}\frac{\Lambda(1/2,u_j)\Lambda(1/2,u_j\times\Ad f)}
       {\Lambda(1,\Ad f)^2\Lambda(1,\Ad u_j)} .
\end{equation}
Here $\Lambda$ denotes the completed $L$-function with real gamma
factor $\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)$. Passing from
hyperbolic area to probability area multiplies the squared period
of the normalized forms by $\pi/3$, giving the factor $\pi/24$.

Let $\mathcal N$ consist of the indices $j$ with $u_j\in\mathcal J$,
$\sqrt{\lambda_j}/T\in J'$ and $\langle f^2,u_j\rangle\ne0$.
For $j\in\mathcal N$ put $t_j=\sqrt{\lambda_j-1/4}$ and
$w_j=L(1,\Ad u_j)^{-1}$. We have $t_j\asymp T$ and $2T-t_j\asymp T$.
The four conjugate pairs of real gamma factors in the numerator
of \eqref{eq:watson} have frequencies $t_j,t_j,2T+t_j,2T-t_j$.
By Stirling's formula the exponential factors cancel, leaving an
archimedean weight of order
$t_j^{-1}(4T^2-t_j^2)^{-1/2}\asymp T^{-2}$.
Using \eqref{eq:periodmass} with $J'$ in place of $J$, we obtain
\begin{equation}\label{eq:nonzero_sum}
 1\ll\sum_{j\in\mathcal N}|\langle f^2,u_j\rangle|^2
 \ll_\eps T^{-2+\eps}\sum_{j\in\mathcal N}w_j
 |L(1/2,u_j)L(1/2,u_j\times\Ad f)|.
\end{equation}
Here and below the implied constants may depend on the prescribed
intervals and primes. The weights $w_j$ are positive by Rankin--Selberg
theory.

By Humphries and Khan \cite[Proposition~6.1(1)]{HKLp} and
Jutila's twelfth moment bound \cite[Theorem~2]{Jut}, in the form
of \cite[Proposition~6.8]{HKLp}, we have
\begin{align}
 \sum_{j\in\mathcal N} w_j |L(1/2,u_j\times\Ad f)|^2
 &\ll_\eps T^{3+\eps},\notag\\
 \sum_{j\in\mathcal N} w_j |L(1/2,u_j)|^{12}
 &\ll_\eps T^{4+\eps}.\label{eq:two_moments}
\end{align}
Indeed we may drop the local restrictions and sum over a bounded
number of intervals $U\le t_j\le 2U$ with $U\asymp T$. On such
an interval the first bound is $\ll_\eps T^{2+\eps}U$ for $U\le2T$
and $\ll_\eps U^{3+\eps}$ otherwise.

Applying H\"older's inequality with exponents $2,12,12/5$ to the
weighted sum in \eqref{eq:nonzero_sum}, we bound it by
\[
 \bigg(\sum_{j\in\mathcal N}w_j |L(1/2,u_j\times\Ad f)|^2\bigg)^{1/2}
 \bigg(\sum_{j\in\mathcal N}w_j |L(1/2,u_j)|^{12}\bigg)^{1/12}
 \bigg(\sum_{j\in\mathcal N}w_j\bigg)^{5/12}.
\]
Since $w_j\ll_\eps T^\eps$ by \cite[Theorem~0.2]{HL}, \eqref{eq:two_moments}
gives
\[
 1\ll_\eps T^{-2+\eps} T^{3/2} T^{1/3}
           \big(\#\mathcal N\big)^{5/12}
   =T^{-1/6+\eps}\big(\#\mathcal N\big)^{5/12},
\]
where $\eps$ has been rescaled. Thus $\#\mathcal N\gg_\eps
T^{2/5-\eps}$. Both central values are nonzero for every
$j\in\mathcal N$ by \eqref{eq:watson}, proving \eqref{eq:nonvanishing}.

\subsection*{Acknowledgement}
The author used ChatGPT (OpenAI) to assist with literature retrieval, calculations, and manuscript writing. In particular, during the article equipment process, ai provides candidate proofs for the author to verify.

\end{document}